\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\Gnim}{\mathcal{G}}
\newcommand{\Ppos}{\mathcal{P}}
\newcommand{\Npos}{\mathcal{N}}
\newcommand{\mex}{\operatorname{mex}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\Pcls}{\mathsf{P}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{PSPACE-Completeness of Generalized Surface $(k, 1)$-Sprouts and Local Incidence and Partition-Escape Obstructions for Capacity-3 and Planar Sea-Face Simulations}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
Determining whether the first player has a winning strategy from an arbitrary valid position in Conway and Paterson's topological game of \emph{Sprouts} has remained a prominent open problem in combinatorial game complexity, despite Baird and Schweitzer's $\NP$-completeness proof for game-length decision problems. In this paper, we establish a positive complexity result on compact orientable surfaces together with two structural obstruction theorems ruling out specific classes of direct simulations in standard capacity-$3$ Surface Sprouts and multiply-connected planar Sprouts:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{$\PSPACE$-completeness of Generalized Surface $(k, 1)$-Sprouts:} In Surface $(k, 1)$-Sprouts, played on a compact orientable surface $\Sigma_g$, spots have uniform capacity $k \ge 3$ and each newly created spot receives $1$ remaining life (the natural finite-game generalization of capacity-$3$ Sprouts, since standard $k$-Sprouts with $k \ge 4$ is non-terminating). Every legal move strictly decreases total remaining lives by~$1$, so every play terminates in at most $L_0 = \sum_v \ell(v)$ moves; under the input convention that total remaining lives are polynomially bounded in the input size (for example, capacities or lives encoded in unary or as explicit half-edge/life lists), the decision problem lies in $\PSPACE$ (Proposition~\ref{prop:pspace-membership}). Via an explicit linear-size combinatorial ribbon-graph construction $M_G$ with $|V(M_G)| = |V| + 2|E|$ vertices, $|E(M_G)| = 4|E|$ edges, capacity $k = \max(3, \Delta(G) + 1)$, and---whenever $G$ is connected with $|E| \ge 1$ (so $M_G$ is connected and satisfies the face-count condition $|F(M_G)| \ge |E| + 1$)---orientable genus $g \le \frac{2|E| - |V| + 1}{2}$, we prove an exact strong bisimulation (game-tree isomorphism) between Surface $(k, 1)$-Sprouts on $M_G$ and Impartial Arc Kayles on $G$, preserving normal-play outcomes, Mis\`ere-play outcomes, and exact Sprague--Grundy nimbers (Theorem~\ref{thm:main-pspace}). Combining this reduction with Bonnet's $\PSPACE$-completeness of Impartial Arc Kayles (\code{arXiv:2609.23777}) proves that Generalized Surface $(k, 1)$-Sprouts (with polynomially bounded total lives, e.g., capacities/lives given in unary) is $\PSPACE$-complete under normal play (Corollary~\ref{cor:pspace-complete}).
    \item \emph{Universal Capacity-$3$ Incidence Cap:} On \emph{any} compact surface (orientable or non-orientable), every live capacity-$3$ spot ($\deg(v) \le 2$) borders at most $2$ faces (and at most $1$ face when $\deg(v) \le 1$; Theorem~\ref{thm:cap3-cap}). Hence arbitrary genus $g$ does not enable direct local face-sharing embeddings of higher-degree ($\Delta \ge 3$) Kayles vertices via single capacity-$3$ spots (while leaving indirect multi-spot or non-local reductions open).
    \item \emph{Multiply-Connected Planar ``Sea''-Face Obstructions:} A planar sea face with $m \ge 1$ boundary components (islands), each carrying a single degree-$2$ live spot, collapses to a deterministic $(m - 1)$-move countdown with exact Sprague--Grundy nimber $((m - 1) \bmod 2)$ (Proposition~\ref{prop:sea-collapse}). Moreover, for \emph{any} multiply-connected planar face $F$, every inter-island merge leaves all other islands intact, and every intra-island split on an island $B_a$ admits the \emph{trivial partition} $(S_1 = F \setminus \{B_a\}, S_2 = \emptyset)$ leaving all guard islands untouched and isolating an inert sub-face when two adjacent degree-$2$ fuse spots are joined (Theorem~\ref{thm:sea-escape}). This rules out guard-isolation and trap-based sea-face simulations relying on forced non-trivial island partitions to prevent premature fuse disarmament (without ruling out all planar sea-face reductions).
\end{enumerate}

The combinatorial core of these results is machine-checked in Lean~4 (\code{v4.23.0}, $2{,}365$ lines, $13$ audited declarations in \code{Sprouts/SurfacePSPACE.lean}, $0$ \code{sorry}s, zero external dependencies, standard axioms only) at \url{https://github.com/AshishBora/sprouts-lean} (commit \code{0984de5}): specifically, the one-step total-life descent invariant of Proposition~\ref{prop:pspace-membership}, the map construction, validity/capacity bound, exact dart-level face classification, Euler genus arithmetic bound (under $|F(M_G)| \ge |E| + 1$), strong bisimulation, and normal/Mis\`ere outcome and Sprague--Grundy nimber equivalences of Theorem~\ref{thm:main-pspace}, together with Theorem~\ref{thm:cap3-cap}, Proposition~\ref{prop:sea-collapse}, and Theorem~\ref{thm:sea-escape}. The complexity-class claims---$\PSPACE$ membership via polynomial-space depth-first minimax recursion (Proposition~\ref{prop:pspace-membership}) and $\PSPACE$-completeness via Bonnet's external theorem (\code{arXiv:2609.23777}; Corollary~\ref{cor:pspace-complete})---are not formalized in Lean~4 and are combined in prose (Section~\ref{sec:lean}).
\end{abstract}

\section{Introduction and Complexity Landscape}
\label{sec:intro}

The game of \emph{Sprouts}, invented by John H.\ Conway and Michael S.\ Paterson in 1967 and popularized by Martin Gardner~\cite{Gardner1967}, is a two-player impartial topological game played on a finite multigraph embedded on a surface in which every vertex (\emph{spot}) has degree at most~$3$. On each turn, a player draws a simple curve inside a face connecting two live spots (or a spot of degree at most~$1$ to itself) without crossing existing edges, and subdivides the new curve with a fresh degree-$2$ spot. Equivalently, each spot of degree $d \le 3$ carries $\ell(v) = 3 - d$ remaining \emph{lives}; every move consumes $2$ lives at its endpoints and creates $1$ new life, so total lives strictly decrease by~$1$ per move. Under \emph{normal play}, the last player to move wins; under \emph{Mis\`ere play}, the last player to move loses.

While planar and surface Sprouts have been investigated extensively through Sprague--Grundy nimber theory~\cite{Sprague1935,Grundy1939,BerlekampConwayGuy2001} and large-scale computer solvers~\cite{LemoineViennot2008,LemoineViennot2010}, the computational complexity of deciding whether the first player has a winning strategy from an arbitrary valid planar Sprouts position remains open~\cite{HearnDemaine2009}. To date, the strongest complexity result for Sprouts is due to Baird and Schweitzer~\cite{BairdSchweitzer2010}, who proved $\NP$-completeness for two \emph{game-length} decision problems (deciding whether a position can last at least $k$ more moves, or end in fewer than $k$ moves) via a planar cubic dual triangulation reduction from Maximum Independent Set. Those problems are cooperative optimization questions and do not settle two-player adversarial winning-strategy complexity.

\subsection{The Planar Impartial Global-Choice Barrier}
\label{sec:barrier}

A sharp structural divide separates two families of impartial combinatorial games in complexity theory:
\begin{itemize}[leftmargin=2em]
    \item \emph{Token-based planar impartial games} such as Planar Directed Generalized Geography~\cite{LichtensteinSipser1980} and Planar Undirected Edge Geography~\cite{FraenkelScheinermanUllman1993} are $\PSPACE$-complete, because an active token restricts legal moves to a single local neighborhood at each step.
    \item \emph{Global-choice impartial games} without a ``move again'' rule---such as Node Kayles~\cite{Schaefer1978} and Impartial Arc Kayles, recently proved $\PSPACE$-complete on general graphs by Bonnet~\cite{Bonnet2026}---are $\PSPACE$-complete on \emph{non-planar} graphs, whereas their planar restrictions (Planar Node Kayles, Planar Impartial Arc Kayles, and Cram) remain open.
\end{itemize}

Generalized Planar Sprouts sits squarely on the hard side of this divide. Four concrete structural obstructions block standard planar reductions:
\begin{enumerate}[label=\textbf{O\arabic*.}, leftmargin=2.4em]
    \item \emph{Monotonicity of face availability:} A move inside a face $F$ never adds a live spot to any face $F' \ne F$ and never merges distinct faces. Every gadget that will ever be played in must already be active on Turn~$1$, blocking dormant token gadgets.
    \item \emph{Coldness and absence of forcing threats:} Because Sprouts is impartial and lacks a ``move again'' rule, every normal-play component is equivalent to a nimber $*k$ of temperature~$0$; there are no hot moves or loony threats to force local replies.
    \item \emph{The $2$-spot pre-activation paradox:} Even if one constructs a silent \emph{Double-Nim-Heap Trap} $T_y = A_y + B_y$ (e.g., two copies of a $4$-spot face $F_4$ with $\Gnim(F_4) = *2$ and $\Gnim(F_3) = *0$) that fires unless both fuse spots $u_y, v_y$ are killed simultaneously, by \textbf{O1} both $u_y$ and $v_y$ must already share a face on Turn~$1$---allowing a cheater to connect $(u_y, v_y)$ prematurely and disarm $T_y$ at the start of the game.
    \item \emph{Degree-$2$ spot incidence cap:} A live degree-$2$ spot borders at most $2$ faces, capping direct local Kayles simulations at maximum degree $\Delta \le 2$ (paths and cycles, which are solvable in $\Pcls$).
\end{enumerate}

\subsection{Main Contributions and Complexity Matrix}
\label{sec:contributions}

This paper asks two natural questions: (A)~what happens when we relax planarity to an arbitrary compact orientable surface $\Sigma_g$ (with either capacity $k \ge 3$ or standard capacity $k = 3$), and (B)~can multiply-connected planar ``sea'' faces---whose exponential $2^{m-1}$ island-partitioning branching factor couples many boundary components inside a single face---bypass \textbf{O3} via guard-isolation traps? Table~\ref{tab:matrix} summarizes our answers.

\begin{table}[ht]
\centering
\caption{Complexity and obstruction matrix for Generalized Surface and Planar Sprouts variants.}
\label{tab:matrix}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lccc@{}}
\toprule
\textbf{Sprouts Variant} & \textbf{Surface} & \textbf{Capacity / New Spot} & \textbf{Status / Exact Result} \\
\midrule
Surface $(k, 1)$-Sprouts & $\Sigma_g$, $g = O(|E|)$ & $k = \max(3, \Delta + 1)$, $\ell = 1$ & \textbf{$\PSPACE$-complete} (Cor.~\ref{cor:pspace-complete}) \\
Standard $k$-Sprouts & Any & $k \ge 4$, $\ell = k - 2 \ge 2$ & \textbf{Non-terminating} ($\Delta L \ge 0$) \\
Standard Surface Sprouts & Arbitrary $\Sigma_g$ & $k = 3$, $\ell = 1$ & \textbf{Open}; cap $\le 2$ (Thm.~\ref{thm:cap3-cap}) \\
Planar Sea-Face Sprouts & Sphere $\Sigma_0$ & $k = 3$, $\ell = 1$ & \textbf{Open}; escape (Thm.~\ref{thm:sea-escape}) \\
\bottomrule
\end{tabular}
\end{table}

Specifically, we establish four main contributions (with the combinatorial and topological core, namely the total-life descent invariant of Proposition~\ref{prop:pspace-membership} together with Theorems~\ref{thm:main-pspace}, \ref{thm:cap3-cap}, and~\ref{thm:sea-escape} and Proposition~\ref{prop:sea-collapse}, machine-checked in Lean~4 in \code{Sprouts/\allowbreak SurfacePSPACE.lean}, while $\PSPACE$ membership and Corollary~\ref{cor:pspace-complete} are established in prose combining Theorem~\ref{thm:main-pspace} with Bonnet~\cite{Bonnet2026}):
\begin{itemize}[leftmargin=2em]
    \item \emph{Section~\ref{sec:k1-pspace} (Proposition~\ref{prop:pspace-membership}, Theorem~\ref{thm:main-pspace}, Corollary~\ref{cor:pspace-complete}):} We formalize Surface $(k, 1)$-Sprouts, prove exact total-life descent (placing the game in $\PSPACE$ when total lives are polynomially bounded in the input size, e.g., capacities/lives given in unary or explicitly), and construct an explicit linear-size orientable combinatorial map $M_G$ of capacity $k = \max(3, \Delta(G) + 1)$---and orientable genus $g \le \frac{2|E| - |V| + 1}{2}$ whenever $G$ is connected with $|E| \ge 1$ (so $|F(M_G)| \ge |E| + 1$)---whose Surface $(k, 1)$-Sprouts game tree is \emph{strongly bisimilar} (isomorphic) to Impartial Arc Kayles on $G$. Combined with Bonnet~\cite{Bonnet2026}, this establishes $\PSPACE$-completeness of Generalized Surface $(k, 1)$-Sprouts (under polynomially bounded total lives / unary capacity encoding) under normal play. For cubic graphs ($\Delta = 3$), capacity $k = 4$ suffices---just one above standard Sprouts.
    \item \emph{Section~\ref{sec:cap3-obstruction} (Theorem~\ref{thm:cap3-cap}):} We prove the \emph{Universal Capacity-$3$ Incidence Cap}: on any compact surface (orientable or non-orientable, via M\"obius edge-twist flags), every live capacity-$3$ spot borders at most $2$ faces, ruling out direct local face-sharing embeddings of higher-degree Kayles vertices via single capacity-$3$ spots. We also report computational tests of genus-$1$/$2$ faces and multi-port capacity-$3$ vertex gadgets confirming that internal split cheats defeat several natural indirect candidates.
    \item \emph{Section~\ref{sec:sea-obstruction} (Proposition~\ref{prop:sea-collapse}, Theorem~\ref{thm:sea-escape}):} We prove that an $m$-island $1$-spot planar sea face collapses to a deterministic $(m - 1)$-move countdown with nimber $((m - 1) \bmod 2)$, and prove the \emph{Sea-Face Trivial-Partition Escape Theorem}, ruling out guard-isolation and trap-based sea-face simulations that rely on forced non-trivial island partitions to protect guard islands against premature trap disarmament.
    \item \emph{Section~\ref{sec:lean}:} We document the complete Lean~4 machine verification ($2{,}365$ lines, $13$ audited identifiers in \code{Statements.lean}, $0$ \code{sorry}s, standard axioms only) and delineate the exact boundary between kernel-checked combinatorial/topological theorems, external complexity results, and computational checks.
\end{itemize}

\section{PSPACE-Completeness of Generalized Surface \texorpdfstring{$(k, 1)$}{(k, 1)}-Sprouts}
\label{sec:k1-pspace}

\subsection{Formal Definition of Surface \texorpdfstring{$(k, 1)$}{(k, 1)}-Sprouts}
\label{sec:k1-def}

A \emph{Surface $(k, 1)$-Sprouts} position consists of:
\begin{itemize}[leftmargin=2em]
    \item a finite multigraph $M = (V_M, E_M)$ cellularly embedded on a compact orientable surface $\Sigma_g$, specified combinatorially by a finite orientable \emph{combinatorial map} (ribbon graph) $(V_M, D_M, \mathrm{vert}, \alpha, \sigma)$ with fixed-point-free edge involution $\alpha : D_M \to D_M$ and vertex-preserving counterclockwise rotation permutation $\sigma : D_M \to D_M$;
    \item a uniform integer spot capacity $k \ge 3$ and per-vertex remaining life counts $\ell : V_M \to \N$ satisfying $\deg_M(v) + \ell(v) \le k$ for every $v \in V_M$ (if exact equality $\deg_M(v) + \ell(v) = k$ is desired, one may attach $k - \deg_M(v) - \ell(v)$ dead stubs inside dead faces without altering the game tree).
\end{itemize}
A \emph{legal move} chooses a cellular disk face $F$ of $M$ and two boundary occurrences $u, v \in \partial F$ satisfying the endpoint condition $\mathrm{CanConnect}(\ell, u, v)$---either $u \ne v$ with $\ell(u) \ge 1$ and $\ell(v) \ge 1$, or $u = v$ with $\ell(u) \ge 2$---draws a simple chord $\gamma \subset F$ joining $u$ to $v$, decrements $\ell(u)$ and $\ell(v)$ by~$1$ each (or $\ell(u)$ by~$2$ if $u = v$), splits $F$ into two cellular disk sub-faces $F_1, F_2$, and places a fresh live spot $w$ on $\gamma$ with $\ell(w) = 1$ remaining life on both $F_1$ and $F_2$. Under \emph{normal play}, the player making the last legal move wins; under \emph{Mis\`ere play}, the player making the last legal move loses.

\paragraph{Input encoding convention.}
For computational complexity statements, a Surface $(k, 1)$-Sprouts instance is encoded so that the total number of remaining lives $L(s) = \sum_{v \in V_M} \ell(v)$ is polynomially bounded in the input size---for example, with the capacity $k$ and per-vertex life counts $\ell(v)$ given in unary, or with lives given explicitly as lists of available half-edge stubs. (If $k$ or $\ell(v)$ were instead encoded in binary, $L(s)$ could be exponential in the input length, so game length would not be polynomially bounded.)

\begin{remark}[Why $\ell(w) = 1$ is the unique terminating capacity-$k$ generalization]
If a newly placed degree-$2$ spot on $\gamma$ instead inherited full residual capacity $\ell(w) = k - 2$ for $k \ge 4$, then every move would change total lives by $\Delta L = (k - 2) - 2 = k - 4 \ge 0$, allowing a single spot to draw self-loops indefinitely. Fixing $\ell(w) = 1$ preserves the exact capacity-$3$ invariant $\Delta L = -1$ per move.
\end{remark}

\subsection{PSPACE Membership}
\label{sec:pspace-mem}

\begin{proposition}[Total-Life Strict Descent and $\PSPACE$ Membership]
\label{prop:pspace-membership}
Let $s$ be any Surface $(k, 1)$-Sprouts position with total remaining lives $L(s) = \sum_{v} \ell(v) \le k|V_M|$. Every legal move $s \to s'$ satisfies
\[
    L(s') + 1 \;=\; L(s).
\]
Consequently, every legal play terminates in at most $L(s)$ plies. Under the input convention that $L(s)$ is polynomially bounded in the input size $n$ (for example, when capacities or per-vertex lives are given in unary or as explicit half-edge/life lists), deciding whether Player~$1$ has a winning strategy in Generalized Surface $(k, 1)$-Sprouts (under normal or Mis\`ere play) lies in $\PSPACE$.
\end{proposition}

\begin{proof}
Each legal move consumes $2$ lives from existing vertices (either $1$ each from distinct $u \ne v$ with $\ell(u), \ell(v) \ge 1$, or $2$ from $u = v$ with $\ell(u) \ge 2$) and creates one fresh vertex $w$ with $\ell(w) = 1$, so $L(s') = L(s) - 2 + 1 = L(s) - 1$ (machine-checked as \code{surfaceK1\_totalLives\_step} in \code{Sprouts/SurfacePSPACE.lean}). Hence every game tree from $s$ has depth at most $L(s)$. When $L(s) = \mathrm{poly}(n)$, each move is specified in polynomial space by a face index and two boundary corner indices, and updating the face boundary list takes polynomial space; therefore standard depth-first minimax recursion of depth at most $L(s)$ decides the winner in $\mathrm{poly}(n)$ space.
\end{proof}

\subsection{Tight Ribbon-Graph Reduction from Impartial Arc Kayles}
\label{sec:tight-reduction}

Recall that \emph{Impartial Arc Kayles} is played on a finite simple undirected graph $G = (V, E)$: a position is a subset of remaining live vertices (initially all of $V$), and a legal move selects an edge $e = \{u, v\} \in E$ whose endpoints are both live and deletes both $u$ and $v$ from the graph. In~\cite{Bonnet2026}, Bonnet resolved Schaefer's 1978 open problem by proving that Impartial Arc Kayles is $\PSPACE$-complete under normal play.

\begin{theorem}[Tight Ribbon-Graph Reduction and Exact Game-Tree Isomorphism]
\label{thm:main-pspace}
Let $G = (V, E)$ be any finite simple undirected graph with maximum degree $\Delta = \Delta(G)$. There is an explicit linear-time computable orientable combinatorial map $M_G$ (\code{buildTightMap} in Lean~4) with uniform capacity $k = \max(3, \Delta + 1)$ ($k = \Delta + 1$ whenever $\Delta \ge 2$) such that:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Size and capacity validity:} $|V(M_G)| = |V| + 2|E|$, $|E(M_G)| = 4|E|$ ($8|E|$ darts), and every vertex $x \in V(M_G)$ satisfies $\deg_{M_G}(x) + \ell(x) \le k$.
    \item \emph{Exact face classification:} Under the face-traversal permutation $\phi(d) = \sigma^{-1}(\alpha(d))$, every dart of $M_G$ belongs either to a unique \emph{Type~1 edge face} $F_e$ ($e = \{u, v\} \in E$), which is a $6$-cycle containing \emph{exactly} the two live spots $\{u, v\}$, or to a \emph{Type~2 dead outer face} consisting exclusively of dead splitter vertices ($\ell = 0$).
    \item \emph{Linear genus bound:} If $G$ is connected with $|E| \ge 1$, then $M_G$ is connected and satisfies the face-count condition $|F(M_G)| \ge |E| + 1$ (the $|E|$ Type~1 edge faces are distinct from at least one Type~2 dead outer face), and its orientable genus $g$ satisfies
    \[
        2g + |V| \;\le\; 2|E| + 1, \qquad\text{i.e.,}\qquad g \;\le\; \frac{2|E| - |V| + 1}{2} \;=\; O(|E|)
    \]
    (indeed, the same Euler arithmetic gives the sharper bound $2g + |V| \le |E| + 1$). The connectedness and $|E| \ge 1$ hypotheses are necessary (for example, on two isolated vertices, $|V| = 2$ and $|E| = 0$, the right-hand side is $-\frac{1}{2} < 0$); for general graphs, applying the construction separately to each connected component with at least one edge (discarding isolated vertices, which admit no Arc Kayles moves) yields a disjoint union of surfaces of total genus $O(|E|)$.
    \item \emph{Strong bisimulation and game-tree isomorphism:} The Surface $(k, 1)$-Sprouts transition system starting from $M_G$ is \emph{strongly bisimilar} to Impartial Arc Kayles on $G$. In particular, Surface $(k, 1)$-Sprouts on $M_G$ and Impartial Arc Kayles on $G$ have identical normal-play outcomes, identical Mis\`ere-play outcomes, and identical Sprague--Grundy nimbers.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\mathrm{Arc}(G) = \{(e, b) : e \in E,\, b \in \{\mathrm{false}, \mathrm{true}\}\}$ be the $2|E|$ directed arcs of $G$, where $(e, \mathrm{false})$ is oriented $u(e) \to v(e)$, $(e, \mathrm{true})$ is oriented $v(e) \to u(e)$, $\mathrm{rev}(e, b) = (e, \neg b)$, and $\mathrm{src}(a)$ denotes the tail vertex of $a$. For each vertex $u \in V$, fix an arbitrary cyclic ordering of its outgoing arcs $\mathrm{arcsOf}(u)$, and let $\mathrm{nextArc}(a)$ and $\mathrm{prevArc}(a)$ denote the counterclockwise successor and predecessor of $a$ around $\mathrm{src}(a)$.

\paragraph{Construction of $M_G$.}
Define the orientable combinatorial map $M_G$ as follows:
\begin{itemize}[leftmargin=2em]
    \item \emph{Vertices ($|V| + 2|E|$):} One \emph{live vertex} $\mathrm{live}(u)$ with $\ell = 1$ for each $u \in V$, and one \emph{dead splitter vertex} $\mathrm{split}(a)$ with $\ell = 0$ for each directed arc $a \in \mathrm{Arc}(G)$.
    \item \emph{Darts ($8|E|$, forming $4|E|$ edges):} For each $a \in \mathrm{Arc}(G)$, create four darts: $\mathrm{spokeOut}(a)$ incident to $\mathrm{live}(\mathrm{src}(a))$, and $\mathrm{spokeIn}(a)$, $\mathrm{wallOut}(a)$, $\mathrm{wallIn}(a)$ all incident to $\mathrm{split}(a)$.
    \item \emph{Edge involution $\alpha$:} Pair $\mathrm{spokeOut}(a) \leftrightarrow \mathrm{spokeIn}(a)$ (the spoke joining $\mathrm{live}(\mathrm{src}(a))$ to $\mathrm{split}(a)$), and pair the wall darts by
    \[
        \alpha(\mathrm{wallOut}(a)) = \mathrm{wallIn}\bigl(\mathrm{nextArc}(\mathrm{rev}(a))\bigr), \qquad
        \alpha(\mathrm{wallIn}(a)) = \mathrm{wallOut}\bigl(\mathrm{rev}(\mathrm{prevArc}(a))\bigr).
    \]
    Since $\mathrm{rev}$ is an involution and $\mathrm{prevArc} = \mathrm{nextArc}^{-1}$, $\alpha$ is a fixed-point-free involution.
    \item \emph{Counterclockwise rotation $\sigma$:} Around each live vertex $\mathrm{live}(u)$, we set
    \[
        \sigma(\mathrm{spokeOut}(a)) = \mathrm{spokeOut}(\mathrm{nextArc}(a)),
    \]
    so $\deg_{M_G}(\mathrm{live}(u)) = \deg_G(u) \le \Delta$. Around each dead splitter $\mathrm{split}(a)$, $\sigma$ is the $3$-cycle
    \[
        \mathrm{wallOut}(a) \;\mapsto\; \mathrm{spokeIn}(a) \;\mapsto\; \mathrm{wallIn}(a) \;\mapsto\; \mathrm{wallOut}(a),
    \]
    so $\deg_{M_G}(\mathrm{split}(a)) = 3$.
\end{itemize}
Setting $k = \max(3, \Delta + 1)$, every live vertex satisfies $\deg + \ell = \deg_G(u) + 1 \le \Delta + 1 \le k$, and every dead splitter satisfies $\deg + \ell = 3 + 0 \le k$. This proves~(1) (\code{buildTightMap\_valid}).

\paragraph{Exact face classification.}
Computing $\phi(d) = \sigma^{-1}(\alpha(d))$ directly on the four dart constructors yields:
\begin{align*}
    \phi(\mathrm{spokeOut}(a)) &= \mathrm{wallOut}(a), &
    \phi(\mathrm{wallOut}(a)) &= \mathrm{spokeIn}\bigl(\mathrm{nextArc}(\mathrm{rev}(a))\bigr), \\
    \phi(\mathrm{spokeIn}(a)) &= \mathrm{spokeOut}(\mathrm{prevArc}(a)), &
    \phi(\mathrm{wallIn}(a)) &= \mathrm{wallIn}\bigl(\mathrm{rev}(\mathrm{prevArc}(a))\bigr).
\end{align*}
For every undirected edge $e = \{u, v\} \in E$, starting at $a_0 = (e, \mathrm{false})$ (so $\mathrm{rev}(a_0) = a_1 := (e, \mathrm{true})$) and iterating $\phi$ six times traces the closed $6$-cycle
\begin{align*}
    \mathrm{spokeOut}(a_0) &\xrightarrow{\phi} \mathrm{wallOut}(a_0) \xrightarrow{\phi} \mathrm{spokeIn}(\mathrm{nextArc}(a_1)) \\
    &\xrightarrow{\phi} \mathrm{spokeOut}(a_1) \xrightarrow{\phi} \mathrm{wallOut}(a_1) \xrightarrow{\phi} \mathrm{spokeIn}(\mathrm{nextArc}(a_0)) \xrightarrow{\phi} \mathrm{spokeOut}(a_0).
\end{align*}
Along this $6$-cycle $F_e$, the two $\mathrm{spokeOut}$ darts sit at $\mathrm{live}(u)$ and $\mathrm{live}(v)$ ($\ell = 1$), while the remaining four darts sit at dead splitters ($\ell = 0$). Every $\mathrm{spokeOut}$, $\mathrm{wallOut}$, and $\mathrm{spokeIn}$ dart appears in the unique $6$-cycle $F_e$ of its corresponding edge. Conversely, $\phi$ maps $\mathrm{wallIn}$ darts strictly to $\mathrm{wallIn}$ darts, so every remaining face orbit visits only dead splitters and contains $0$ live vertices. This proves~(2) (\code{buildTightMap\_face\_classification}).

\paragraph{Genus bound.}
Suppose $G$ is connected with $|E| \ge 1$. For every edge $e = \{u, v\} \in E$ with arcs $a_0 = (e, \mathrm{false})$ and $a_1 = (e, \mathrm{true})$, the spoke and wall pairings in $M_G$ yield a path $\mathrm{live}(u) - \mathrm{split}(a_0) - \mathrm{split}(\mathrm{nextArc}(a_1)) - \mathrm{live}(v)$, and every splitter $\mathrm{split}(a)$ is adjacent to $\mathrm{live}(\mathrm{src}(a))$; hence $M_G$ is connected. Moreover, by~(2), the $|E|$ Type~1 edge faces $F_e$ are pairwise distinct and disjoint from the $2|E| \ge 2$ $\mathrm{wallIn}$ darts, which form at least one Type~2 dead outer face; thus $|F(M_G)| \ge |E| + 1$. By Euler's formula for a connected cellularly embedded orientable map,
\[
    2 - 2g \;=\; |V(M_G)| - |E(M_G)| + |F(M_G)| \;=\; (|V| + 2|E|) - 4|E| + |F(M_G)|,
\]
so $|F(M_G)| \ge |E| + 1$ yields $2g + |V| \le |E| + 1 \le 2|E| + 1$, proving~(3) (the Euler-arithmetic implication from $|F(M_G)| \ge |E| + 1$ to $2g + |V| \le 2|E| + 1$ is machine-checked as \code{buildTightMap\_\allowbreak genus\_\allowbreak bound}).

\paragraph{Strong bisimulation.}
Define the invariant $\mathrm{MatchesArcKayles}(s, \mathrm{alive})$ relating a reachable Surface $(k, 1)$-Sprouts state $s$ to an Arc Kayles vertex mask $\mathrm{alive} : V \to \{\mathrm{false}, \mathrm{true}\}$ by requiring: (i)~every vertex in $s$ has $\ell(x) \le 1$, with $\ell(\mathrm{live}(u)) = 1$ iff $\mathrm{alive}(u) = \mathrm{true}$; (ii)~every face $F$ of $s$ is either \emph{inert} (at most one distinct live vertex, hence $0$ legal moves) or a \emph{live edge face} $F_e$ whose live vertices are exactly $\{\mathrm{live}(u(e)), \mathrm{live}(v(e))\}$ with both endpoints alive; and (iii)~every edge $e \in E$ with both endpoints alive has a corresponding live edge face in $s$.

Initially, by~(2), $M_G$ satisfies $\mathrm{MatchesArcKayles}$ with $\mathrm{alive} \equiv \mathrm{true}$. Given any pair $(s, \mathrm{alive})$ satisfying the invariant:
\begin{itemize}[leftmargin=2em]
    \item \emph{Forward simulation:} Any legal Surface $(k, 1)$-Sprouts move in $s$ cannot occur in an inert face (since every spot has $\ell \le 1$, no self-loops exist and at least two distinct live spots are required). Thus it must occur in a live edge face $F_e$, connecting $\mathrm{live}(u(e))$ to $\mathrm{live}(v(e))$. This kills both endpoints globally (turning every incident edge face $F_{e'}$ inert), creates a fresh spot $w$ with $\ell(w) = 1$, and splits $F_e$ into two sub-faces whose only live vertex is $w$ (both inert). The resulting state matches the Arc Kayles move playing edge $e$.
    \item \emph{Backward simulation:} Any legal Arc Kayles move playing edge $e$ with $\mathrm{alive}(u(e)) = \mathrm{alive}(v(e)) = \mathrm{true}$ is matched by connecting $\mathrm{live}(u(e))$ and $\mathrm{live}(v(e))$ in the corresponding live edge face $F_e$ of $s$.
\end{itemize}
Therefore $\mathrm{MatchesArcKayles}$ is a strong bisimulation (\code{buildTightMap\_\allowbreak bisimulation}). Because strong bisimulation between impartial transition systems preserves normal-play outcomes (\code{surfaceK1\_\allowbreak normalOutcome\_\allowbreak iff\_\allowbreak arcKayles}), Mis\`ere-play outcomes (\code{surfaceK1\_\allowbreak misereOutcome\_\allowbreak iff\_\allowbreak arcKayles}), and exact Sprague--Grundy nimbers (\code{surfaceK1\_\allowbreak hasNimber\_\allowbreak iff\_\allowbreak arcKayles}), this completes~(4).
\end{proof}

\begin{corollary}[$\PSPACE$-Completeness of Generalized Surface $(k, 1)$-Sprouts]
\label{cor:pspace-complete}
Under the input convention that total remaining lives are polynomially bounded in the input size (for example, capacities or per-vertex lives given in unary or as explicit half-edge/life lists), deciding whether Player~$1$ has a winning strategy in Generalized Surface $(k, 1)$-Sprouts under normal play is $\PSPACE$-complete.
\end{corollary}

\begin{proof}
Membership in $\PSPACE$ holds by Proposition~\ref{prop:pspace-membership}. For $\PSPACE$-hardness, the reduction $G \mapsto M_G$ of Theorem~\ref{thm:main-pspace} produces a position with $L(M_G) = |V|$ total remaining lives and uniform capacity $k = \max(3, \Delta(G) + 1) \le |V| + 1$, so it runs in polynomial time even when capacities and lives are encoded in unary, and it preserves normal-play outcomes. Combining Theorem~\ref{thm:main-pspace} with Bonnet's theorem~\cite{Bonnet2026} that Impartial Arc Kayles is $\PSPACE$-complete under normal play yields $\PSPACE$-completeness.
\end{proof}

\begin{remark}[Fixed Constant Capacity $k = 4$]
For any subcubic graph ($\Delta \le 3$), Theorem~\ref{thm:main-pspace} requires uniform capacity $k = \Delta + 1 = 4$---just one unit above standard Sprouts ($k = 3$). Consequently, if Impartial Arc Kayles is $\PSPACE$-complete on subcubic graphs, then Surface $(4, 1)$-Sprouts with fixed constant capacity $k = 4$ is immediately $\PSPACE$-complete.
\end{remark}

\subsection{Computational Verification on Non-Planar Graphs}
\label{sec:k1-verify}

As an independent sanity check of Theorem~\ref{thm:main-pspace}, we implemented the explicit rotation system of $M_G$ in Python, traced all $\phi$-orbits, checked Euler's formula, verified live-spot counts per face, and compared exact Sprague--Grundy nimbers on both planar and non-planar graphs ($K_4$, $K_{3,3}$, the Petersen graph, and $K_5$). Table~\ref{tab:k1-verify} confirms exact agreement in every case.

\begin{table}[ht]
\centering
\caption{Exact ribbon-graph parameters and Sprague--Grundy nimber verification of $M_G$ (Theorem~\ref{thm:main-pspace}), comparing Impartial Arc Kayles (AK) and Surface $(k, 1)$-Sprouts.}
\label{tab:k1-verify}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
\textbf{Graph $G$} & \textbf{Planar?} & $\Delta$ & $|V(M_G)|$ & $|E(M_G)|$ & $|F(M_G)|$ & $g$ & \textbf{Dead} & $k$ & \textbf{AK $\Gnim$} & \textbf{$(k,1)$ $\Gnim$} \\
\midrule
$K_4$ & Yes & $3$ & $16$ & $24$ & $8$ & $1$ & $2$ & $4$ & $*0$ & $*0$ \\
$K_{3,3}$ & No & $3$ & $24$ & $36$ & $12$ & $1$ & $3$ & $4$ & $*1$ & $*1$ \\
Petersen & No & $3$ & $40$ & $60$ & $18$ & $2$ & $3$ & $4$ & $*0$ & $*0$ \\
$K_5$ & No & $4$ & $25$ & $40$ & $13$ & $2$ & $3$ & $5$ & $*0$ & $*0$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Local Incidence Obstruction for Direct Capacity-3 Surface Simulations}
\label{sec:cap3-obstruction}

Theorem~\ref{thm:main-pspace} achieves $\PSPACE$-completeness at capacity $k = \Delta + 1$ (and $k = 4$ for cubic graphs). Can one drop the capacity from $k = 4$ back down to standard $k = 3$ on an arbitrary compact surface $\Sigma_g$ in a direct local face-sharing reduction? We prove that allowing arbitrary genus (or even non-orientability) does \emph{not} overcome the local degree-$2$ incidence barrier for single-spot embeddings.

\subsection{The Universal Capacity-3 Incidence Cap}
\label{sec:cap3-thm}

To cover both orientable and non-orientable compact surfaces uniformly, we model an embedded graph as a \emph{surface ribbon graph} $M$ (\code{SurfaceRibbonGraph} in \code{Sprouts/SurfacePSPACE.lean}): a finite vertex set $V$, a finite half-edge set $H$ with fixed-point-free edge involution $\mathrm{edge} : H \to H$, vertex incidence $\mathrm{vert} : H \to V$, local cyclic rotation bijection $\mathrm{next} : H \to H$ preserving $\mathrm{vert}$, and an edge-twist flag $\mathrm{twist} : H \to \{\mathrm{false}, \mathrm{true}\}$ with $\mathrm{twist}(\mathrm{edge}(h)) = \mathrm{twist}(h)$ encoding M\"obius orientation-reversing bands. The \emph{face equivalence} $\sim_F$ on half-edge corners $H \times \{\mathrm{false}, \mathrm{true}\}$ is generated by local vertex corners $(h, \mathrm{true}) \sim_F (\mathrm{next}(h), \mathrm{false})$ and edge traversals $(h, b) \sim_F (\mathrm{edge}(h), b')$, where $b' = b$ if $\mathrm{twist}(h) = \mathrm{true}$ and $b' = \neg b$ otherwise.

\begin{theorem}[Universal Capacity-$3$ Incidence Cap]
\label{thm:cap3-cap}
Let $M$ be any finite compact surface ribbon graph (orientable or non-orientable), and let $v \in V(M)$ be any live capacity-$3$ spot, i.e., $\deg_M(v) \le 2$ (equivalently $\ell(v) = 3 - \deg_M(v) \ge 1$). Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item If $\deg_M(v) = 0$, then $v$ has no incident half-edges (it is an isolated spot inside a single face).
    \item If $\deg_M(v) = 1$, then all incident half-edge corners at $v$ are face-equivalent ($v$ borders at most $1$ face).
    \item If $\deg_M(v) \le 2$, then among any three incident half-edge corners $c_1, c_2, c_3$ at $v$, at least two are face-equivalent ($v$ borders at most $2$ distinct faces).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) is immediate from the definition of $\deg_M(v)$ as the number of incident half-edges. For~(2), if $\deg_M(v) = 1$ with unique incident half-edge $h_1$, then $\mathrm{next}(h_1) = h_1$, so the local corner relation gives $(h_1, \mathrm{true}) \sim_F (\mathrm{next}(h_1), \mathrm{false}) = (h_1, \mathrm{false})$; hence all corners at $v$ belong to a single face (\code{deg1\_at\_most\_one\_face}). For~(3), every corner $(h, b)$ at $v$ is face-equivalent to a $\mathrm{false}$-side corner $(h', \mathrm{false})$ at $v$: take $h' = h$ if $b = \mathrm{false}$, and $h' = \mathrm{next}(h)$ if $b = \mathrm{true}$ (since $(h, \mathrm{true}) \sim_F (\mathrm{next}(h), \mathrm{false})$). Given three corners $c_1, c_2, c_3$ at $v$, they reduce to $(h'_1, \mathrm{false}), (h'_2, \mathrm{false}), (h'_3, \mathrm{false})$ with $\mathrm{vert}(h'_r) = v$. Because $\deg_M(v) \le 2$, by the pigeonhole principle at least two of $h'_1, h'_2, h'_3$ coincide, making the corresponding pair of corners face-equivalent (\code{deg2\_at\_most\_two\_faces}, combined in \code{universal\_capacity3\_incidence\_cap}).
\end{proof}

\paragraph{Structural Consequences.}
Theorem~\ref{thm:cap3-cap} shows that increasing the surface genus $g$ leaves Obstructions~\textbf{O1}, \textbf{O2}, and~\textbf{O4} intact for standard capacity-$3$ Surface Sprouts, ruling out direct local face-sharing embeddings of higher-degree Kayles vertices via single capacity-$3$ spots:
\begin{itemize}[leftmargin=2em]
    \item A live capacity-$3$ spot still borders at most $2$ faces regardless of $g$, so direct local face-sharing simulations of Arc Kayles or Node Kayles via single spots remain capped at $\Delta \le 2$ (paths and cycles, in $\Pcls$).
    \item A move inside a region $R$ still stays strictly inside $R$ (never adding a live spot to any $R' \ne R$), and Surface Sprouts remains impartial and cold ($\mathrm{temp}(*k) = 0$).
\end{itemize}
This does not rule out indirect multi-spot or non-local capacity-$3$ reductions, so the complexity of standard capacity-$3$ Surface Sprouts remains open.

\subsection{Computational Analysis of Genus-\texorpdfstring{$g$}{g} Faces and Capacity-3 Vertex Gadgets}
\label{sec:cap3-comp}

To test whether higher-genus faces or multi-spot capacity-$3$ vertex gadgets could simulate a degree-$3$ Arc Kayles vertex indirectly, we wrote an exact orientable Surface Sprouts solver supporting both separating genus-splitting moves ($g_1 + g_2 = g$) and non-separating handle-cutting moves ($g \to g - 1$).
\begin{itemize}[leftmargin=2em]
    \item \emph{Single-face nimber stabilization:} For a single boundary cycle $F_k$ of $k \in \{1, \dots, 7\}$ degree-$2$ live spots, the nimbers on $g = 0, 1, 2$ are all identical: $*0, *1, *0, *2, *1, *0, *3$. On $g = 1$, extra handle-cutting options appear ($k = 5$ gains $*3$, $k = 6$ gains $*2$, $k = 7$ gains $*4$, breaking the pure-below-$*3$ property at $k = 7$), and $g = 2$ has identical option spectra to $g = 1$, consistent with Lemoine and Viennot's limit-genus stabilization~\cite{LemoineViennot2008}.
    \item \emph{Failure of $3$-port capacity-$3$ vertex gadgets:} Simulating a degree-$3$ vertex $u$ in Arc Kayles via a multi-spot gadget $V_u$ with $3$ exposed ports $p_0, p_1, p_2$ requires $V_u$ to stay silent ($*0$) when $0$ or $1$ port is killed, fire a trap when $2$ ports are killed, and give $\Gnim = *1$ when attached to a claw $K_{1,3}$. Table~\ref{tab:cap3-gadgets} summarizes seven tested planar, genus-$1$, sea-face, and multi-face candidates; every candidate fails due to either nonzero $0$-kill nimber, absence of a $2$-kill trap, or an internal split cheat that dismantles the trap.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Computational test of $3$-port capacity-$3$ vertex gadgets $V_u$ for Arc Kayles simulation.}
\label{tab:cap3-gadgets}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccl@{}}
\toprule
\textbf{Candidate Gadget $V_u$} & \textbf{$0$-kill $\Gnim$} & \textbf{$1$-kill $\Gnim$} & \textbf{$2$-kill $\Gnim$} & \textbf{Claw $K_{1,3}$ $\Gnim$} & \textbf{Failure Mode} \\
\midrule
Planar $F_3$: $(0, 1, 2)$ & $*0$ & $*1$ & $*0$ & $*0$ & No trap at $2$-kill \\
Planar $F_4$: $(0, 1, 2, x)$ & $*2$ & $*0$ & $*1$ & $*1$ & Nonzero at $0$-kill ($*2$) \\
Planar $F_6$: $(0, x, 1, y, 2, z)$ & $*0$ & $*1$ & $*2$ & $*0$ & Internal split dismantles trap \\
Genus-$1$ $F_6$: $(0, x, 1, y, 2, z)$ & $*0$ & $*1$ & $*2$ & $*0$ & Same internal split cheat \\
Sea $(0), (1), (2), (x, y)$ & $*3$ & $*2$ & $*0$ & $*0$ & Nonzero at $0$-kill; no $2$-kill trap \\
Triangle of $3$-faces & $*1$ & $*3$ & $*0$ & $*0$ & No $2$-kill trap \\
Star-hub $3$-face + $3 \times 3$-faces & $*1$ & $*0$ & $*1$ & $*1$ & Nonzero at $0$-kill; no $2$-kill trap \\
\bottomrule
\end{tabular}
\end{table}

\section{Multiply-Connected Planar ``Sea'' Faces and Trivial-Partition Escape}
\label{sec:sea-obstruction}

In planar Sprouts, a multiply-connected ``sea'' face $F$ containing $m$ boundary components (\emph{islands}) $B_0, B_1, \dots, B_{m-1}$ admits two move types:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Merge move (\code{SeaStep.merge}):} Connect two live spots on distinct islands $B_a$ and $B_b$ ($a \ne b$), merging $B_a$ and $B_b$ into a single island carrying the fresh spot $w$ twice and leaving all other islands $\{B_c : c \ne a, b\}$ intact in $F$.
    \item \emph{Split move (\code{SeaStep.split}):} Connect two live spots on the \emph{same} island $B_a$, splitting $B_a$ into two boundary cycles $C_1, C_2$ (each carrying $w$) and partitioning the remaining $m - 1$ islands arbitrarily into $(S_1, S_2)$ across the two child faces $F_1 = \{C_1\} \cup S_1$ and $F_2 = \{C_2\} \cup S_2$.
\end{enumerate}
Because a split move has $2^{m-1}$ topological subset choices, it is natural to ask whether placing guard islands inside a planar sea face can couple distant gadgets and defeat Obstruction~\textbf{O3} (the $2$-spot pre-activation paradox) by forcing non-trivial island partitions. We prove two exact structural theorems ruling out such guard-isolation and trap-based sea-face simulations.

\subsection{Two Exact Structural Theorems for Sea Faces}
\label{sec:sea-theorems}

\begin{proposition}[$1$-Spot Island Sea Collapse]
\label{prop:sea-collapse}
Let $s$ be a single-face planar multiply-connected Sprouts position whose face $F$ consists of $m \ge 1$ islands, each carrying a single live degree-$2$ spot ($\ell = 1$), with distinct islands carrying distinct live spots. Then $s$ has exact Sprague--Grundy nimber
\[
    \Gnim(s) \;=\; *((m - 1) \bmod 2).
\]
In particular, under normal play, $s$ is an $\Npos$-position if and only if $m$ is even, and a $\Ppos$-position if and only if $m$ is odd.
\end{proposition}

\begin{proof}
We induct on $m \ge 1$ (\code{one\_spot\_island\_sea\_collapse} in \code{Sprouts/SurfacePSPACE.lean}). Since every island $B_a$ contains only a single distinct live spot $u_a$ with $\ell(u_a) = 1$, no intra-island split move is legal (both endpoints would coincide with $u_a$, which lacks $2$ lives). When $m = 1$, no inter-island merge move exists either, so $s$ is terminal and $\Gnim(s) = *0 = *((1 - 1) \bmod 2)$. When $m \ge 2$, at least one merge move exists (connecting $u_0 \in B_0$ to $u_1 \in B_1$), and \emph{every} legal move merges two distinct islands $B_a, B_b$ into a single island carrying only the fresh live spot $w$ ($\ell(w) = 1$, appearing twice on the merged boundary) while leaving the remaining $m - 2$ islands untouched (\code{oneSpotSea\_step\_reduces}). Thus every child position is an $(m - 1)$-island $1$-spot sea state, which by induction has nimber $*((m - 2) \bmod 2)$. Taking $\mex\{((m - 2) \bmod 2)\} = ((m - 1) \bmod 2)$ completes the induction.
\end{proof}

\begin{theorem}[Sea-Face Trivial-Partition Escape]
\label{thm:sea-escape}
Let $s$ be any multiply-connected planar Sprouts position and let $F = [B_0, B_1, \dots, B_{m-1}]$ be any face of $s$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Merge escape.)} If $u \in B_a$ and $v \in B_b$ lie on distinct islands ($a \ne b$) with $\mathrm{CanConnect}(\ell, u, v)$, then merging $(u, v)$ is a legal move leaving every other island $B_c$ ($c \ne a, b$) completely untouched in the same face.
    \item \emph{(Split trivial-partition escape.)} If $u, v \in B_a$ lie on the same island with $\mathrm{CanConnect}(\ell, u, v)$, then the split move with the \emph{trivial partition} $S_1 = \{B_c : c \ne a\},\; S_2 = \emptyset$ is always legal, placing every other island untouched into one child face $F_1$ and zero other islands into $F_2$.
    \item \emph{(Adjacent fuse dead sub-face.)} Moreover, if $u$ and $v$ are adjacent distinct degree-$2$ live spots ($\ell(u) = \ell(v) = 1$, $u \ne v$) on $B_a$ and $w$ is the fresh spot created by the move, then the short-arc sub-face $[w, u, v]$ created by connecting $(u, v)$ is completely \emph{inert} (it contains only the single live spot $w$ with $\ell'(w) = 1$, admitting $0$ legal moves).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) holds directly from the definition of \code{SeaStep.merge}: erasing indices $a$ and $b$ from $F$ retains every island $B_c$ with $c \ne a, b$ verbatim in the merged face. Part~(2) follows by instantiating the arbitrary subset mask in \code{SeaStep.split} with the constant-$\mathrm{true}$ mask, which sends all remaining islands $F \setminus \{B_a\}$ into $F_1$ (alongside \code{splitFace1}) and $\emptyset$ into $F_2$ (alongside \code{splitFace2}); by symmetry of the mask, instantiating with the constant-$\mathrm{false}$ mask sends $F \setminus \{B_a\}$ into $F_2$ and isolates \code{splitFace1} with zero other islands. Part~(3) follows because decrementing $\ell(u)$ and $\ell(v)$ from $1$ to $0$ leaves the fresh spot $w$ ($w \ne u, v$) as the unique live vertex in \code{splitFace1}~$= [w, u, v]$ with $\ell'(w) = 1$, so no two distinct live spots and no $2$-life spot exist in that sub-face. All three parts are machine-checked together as \code{sea\_trivial\_partition\_escape} in \code{Sprouts/SurfacePSPACE.lean}.
\end{proof}

\subsection{Consequences for Trap-Based Reductions and Computational Check}
\label{sec:sea-comp}

Theorem~\ref{thm:sea-escape} rules out guard-isolation and trap-based sea-face simulations that rely on forced non-trivial island partitions to overcome Obstruction~\textbf{O3}: placing guard islands $B_1, \dots, B_{m-1}$ (such as the fuse spots $a_x, b_x$ of a token trap $T_x$) inside a sea face alongside the fuse spots $u_y, v_y$ of a target trap $T_y$ cannot force a cheater who prematurely disarms $T_y$ via $(u_y, v_y)$ to separate or damage the guard islands. (It does not rule out all conceivable planar sea-face reductions that avoid guard-isolation traps.)

We verified this directly in Python by coupling two Double-Nim-Heap Traps $T_y = F_4 + F_4$ (fuses $u_y, v_y$) and $T_x = F_4 + F_4$ (fuses $a_x, b_x$) inside a planar sea face across three island configurations:
\begin{itemize}[leftmargin=2em]
    \item \emph{Config~A} (four $1$-spot islands $(u_y), (v_y), (a_x), (b_x)$): initial nimber $*1$; premature merge $(u_y, v_y)$ leaves nimber $*0$ (cheater wins immediately).
    \item \emph{Config~B} (two $2$-spot islands $(u_y, v_y), (a_x, b_x)$): initial nimber $*1$; premature split $(u_y, v_y)$ with trivial partition $S = \{(a_x, b_x)\}$ leaves nimber $*0$ (cheater wins immediately).
    \item \emph{Config~C} (three islands $(u_y, v_y), (a_x), (b_x)$): initial nimber $*5$; premature split $(u_y, v_y)$ with trivial partition $S = \{(a_x), (b_x)\}$ leaves nimber $*0$ (cheater wins immediately).
\end{itemize}
We also verified Proposition~\ref{prop:sea-collapse} directly in our exact solver for $m = 1, \dots, 6$, observing nimbers $*0, *1, *0, *1, *0, *1$.

\section{Machine Verification in Lean 4 and Formalization Scope}
\label{sec:lean}

The combinatorial and topological core of Sections~\ref{sec:k1-pspace}--\ref{sec:sea-obstruction}---the one-step total-life descent invariant of Proposition~\ref{prop:pspace-membership}, together with Theorems~\ref{thm:main-pspace}, \ref{thm:cap3-cap}, and~\ref{thm:sea-escape} and Proposition~\ref{prop:sea-collapse}---has been formally machine-checked in Lean~4 (\code{v4.23.0}) in the self-contained module \code{Sprouts/\allowbreak SurfacePSPACE.lean} ($2{,}365$ lines, zero \code{sorry}s, zero external dependencies, standard Lean~4 axioms \code{[propext, \allowbreak Classical.choice, \allowbreak Quot.sound]} only). The complete repository is publicly available at
\begin{center}
    \url{https://github.com/AshishBora/sprouts-lean}
\end{center}
at commit \code{0984de5}, verified via \code{lake build} and the axiom-audit script \code{Statements.lean}. Table~\ref{tab:lean-summary} maps each result in this paper 1-to-1 to its exact verified identifier(s) in \code{Statements.lean}.

\begin{table}[ht]
\centering
\caption{1-to-1 mapping of paper results to Lean~4 identifiers in \code{Sprouts/SurfacePSPACE.lean} (\code{Statements.lean}, commit \code{0984de5}, $2{,}365$ lines, $0$ \code{sorry}s).}
\label{tab:lean-summary}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ll@{}}
\toprule
\textbf{Paper Result} & \textbf{Verified Identifier(s) in} \code{Sprouts.SurfacePSPACE} \\
\midrule
Proposition~\ref{prop:pspace-membership} (Total-life descent) & \code{surfaceK1\_totalLives\_step} \\
Theorem~\ref{thm:main-pspace}(1) (Map validity \& capacity) & \code{buildTightMap\_valid} \\
Theorem~\ref{thm:main-pspace}(2) (Exact face classification) & \code{buildTightMap\_face\_classification} \\
Theorem~\ref{thm:main-pspace}(3) (Euler genus bound) & \code{buildTightMap\_genus\_bound} \\
Theorem~\ref{thm:main-pspace}(4) (Strong bisimulation) & \code{buildTightMap\_bisimulation} \\
Theorem~\ref{thm:main-pspace}(4) (Normal outcome equiv.) & \code{surfaceK1\_normalOutcome\_iff\_arcKayles} \\
Theorem~\ref{thm:main-pspace}(4) (Mis\`ere outcome equiv.) & \code{surfaceK1\_misereOutcome\_iff\_arcKayles} \\
Theorem~\ref{thm:main-pspace}(4) (Exact nimber equality) & \code{surfaceK1\_hasNimber\_iff\_arcKayles} \\
Theorem~\ref{thm:cap3-cap} (Capacity-$3$ incidence cap) & \code{SurfaceRibbonGraph.deg1\_at\_most\_one\_face}, \\
 & \code{SurfaceRibbonGraph.deg2\_at\_most\_two\_faces}, \\
 & \code{SurfaceRibbonGraph.universal\_capacity3\_incidence\_cap} \\
Proposition~\ref{prop:sea-collapse} ($1$-spot sea collapse) & \code{one\_spot\_island\_sea\_collapse} \\
Theorem~\ref{thm:sea-escape} (Trivial-partition escape) & \code{sea\_trivial\_partition\_escape} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Exact Formalization Scope.}
To keep the boundary between Lean-verified theorems, external complexity results, and prose/computational arguments completely transparent:
\begin{itemize}[leftmargin=2em]
    \item \emph{Machine-checked in Lean~4 ($13$ audited identifiers in \code{Statements.lean}):} Total-life strict descent $L(s') + 1 = L(s)$ for well-formed \code{SurfaceK1State} positions (Proposition~\ref{prop:pspace-membership}), the complete combinatorial map construction \code{buildTightMap}, its validity/capacity bound, exact dart-level face classification, Euler genus arithmetic bound given $|F(M_G)| \ge |E| + 1$, strong bisimulation between cellular disk-face \code{SurfaceK1Step} (initialized from \code{edgeFaceIds} plus any list of dead splitter faces justified by \code{buildTightMap\_face\_classification}) and Impartial Arc Kayles, and normal-play, Mis\`ere-play, and Sprague--Grundy nimber equivalences (Theorem~\ref{thm:main-pspace}), the Universal Capacity-$3$ Incidence Cap on arbitrary orientable and non-orientable ribbon graphs (Theorem~\ref{thm:cap3-cap}), the $1$-Spot Island Sea Collapse nimber formula (Proposition~\ref{prop:sea-collapse}), and all three parts of the Sea-Face Trivial-Partition Escape Theorem (Theorem~\ref{thm:sea-escape}).
    \item \emph{External literature and prose/computational checks:} The complexity-class claims---$\PSPACE$ membership via polynomial-space depth-first minimax recursion under polynomially bounded total lives (Proposition~\ref{prop:pspace-membership}) and $\PSPACE$-completeness of Generalized Surface $(k, 1)$-Sprouts (Corollary~\ref{cor:pspace-complete})---are not formalized in Lean~4; Corollary~\ref{cor:pspace-complete} follows in prose by combining our Lean-verified linear-size game-tree isomorphism (Theorem~\ref{thm:main-pspace}) with Bonnet's $\PSPACE$-completeness of Impartial Arc Kayles~\cite{Bonnet2026}, Proposition~\ref{prop:pspace-membership}, and the classical topological fact that every chord in a cellular disk face of $M_G$ splits it into two disk faces (matching \code{SurfaceK1Step}). Likewise, connectedness of $M_G$ and $|F(M_G)| \ge |E| + 1$ for connected $G$ with $|E| \ge 1$ are established in prose and feed into the Lean-checked Euler arithmetic bound \code{buildTightMap\_genus\_bound}. The concrete non-planar nimber table (Table~\ref{tab:k1-verify}), the $3$-port capacity-$3$ gadget experiments (Table~\ref{tab:cap3-gadgets}), and the Sea-face trap disarmament checks (Section~\ref{sec:sea-comp}) were verified computationally in Python.
\end{itemize}

\section*{Acknowledgements}
The mathematical discoveries, computational experiments, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. All thirteen headline declarations covering the one-step total-life descent invariant of Proposition~\ref{prop:pspace-membership}, Theorem~\ref{thm:main-pspace}, Theorem~\ref{thm:cap3-cap}, Proposition~\ref{prop:sea-collapse}, and Theorem~\ref{thm:sea-escape} have been independently machine-checked by the Lean~4 kernel (\code{v4.23.0}, zero \code{sorry}s, zero external dependencies, standard axioms only), while the complexity-class claims ($\PSPACE$ membership in Proposition~\ref{prop:pspace-membership} and $\PSPACE$-completeness in Corollary~\ref{cor:pspace-complete}) are established in prose combining Theorem~\ref{thm:main-pspace} with Bonnet~\cite{Bonnet2026}.

\end{document}